\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\title{When analytic inelastic form-factor bounds are sharp:\\
Entire completion and the global-growth obstruction}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{25 December 2026 (Revision 2)}
\begin{document}
\maketitle
\begin{abstract}
When an elastic scattering channel becomes inelastic, a Watson-phase constraint on form factors is weakened, but the full form-factor Gram inequality imposes a changing cost in both quadratures. We derive an exact first-variation formula for the complete weighted scalar Hardy--Gram optimum and show that it can have either sign. We then establish both signs for a genuine analytic, pole-free, symmetric unitary two-channel right-cut partial-wave family with relativistic thresholds, treating the phase and modulus as coupled and holding the weight fixed within each comparison. For a narrow elastic band and sufficiently small elastic weighting the relaxed optimum gives a strictly increasing lower bound relative to an attainable decoupled two-channel baseline. For a sufficiently large elastic weighting a real constant-source analytic two-channel production vector gives a strictly decreasing feasible spectral cost relative to that same baseline. Thus the actual constrained infimum changes in opposite directions, both of order the squared coupling, without assuming that an optimal scalar form factor has an analytic second channel. We further prove exact equality of the scalar and genuine analytic two-channel infima with unrestricted real entire sources, by weighted dense completion of the second channel at every small positive coupling. Thus the physical-in-this-class weak-coupling derivative is precisely the relaxed quadratic. In contrast, imposing global polynomial bounds on the entire source vector forces constant sources at these weights and yields a strictly higher first-order optimum for every positive elastic weight. The gap is proved from the distinct high-energy behavior of the optimal scalar tangent and every constant-source tangent. The model is not a crossing-complete local quantum field theory; neither the unrestricted complex growth nor the purpose-chosen weights are asserted to be compatible with all microscopic QCD constraints.
\end{abstract}

\section{Question and analytic relaxation}
Unitarity bounds on form factors combine positive weighted spectral integrals, analytic continuation, and elastic phase information in disk extremal problems \cite{abbas}. The form-factor bootstrap uses positivity of the Gram matrix of in/out and local-operator states \cite[Eqs.~(3.17)--(3.18)]{kkp}. Coupled-channel Omn\`es methods impose analytic production unitarity \cite{mo}. We ask whether opening an inelastic channel necessarily reduces the best weighted spectral lower demand. A relaxed lower estimate obtained by discarding the real inelastic quadrature cannot answer this question. Our result uses the complete Gram functional, including both quadratures, then treats a genuinely analytic coupled-channel family rather than changing modulus at fixed phase by fiat.

In a normalization absorbing common phase-space constants into the weight, the Gram inequality at scalar form factor \(F_1\) and spectral density \(\rho_{\mathcal O}\), with \(S_{11}=\eta e^{2i\delta}\), \(x=\rho_1>0\) the channel-1 phase-space factor, is
\[
 \begin{pmatrix}
 1&S_{11}^*&\sqrt{x} F_1^*\\
 S_{11}&1&\sqrt{x}F_1\\
 \sqrt{x}F_1&\sqrt{x} F_1^*&\rho_{\mathcal O}
 \end{pmatrix}\succeq0.
\]
Writing \(u=e^{-i\delta}F_1\), its Schur complement for \(\eta<1\) is
\begin{equation}\label{eq:gram}
 \rho_{\mathcal O}\ge x\left[\frac{2(\re u)^2}{1+\eta}
                          +\frac{2(\im u)^2}{1-\eta}\right].
\end{equation}
If \(\eta=1\), positivity requires \(\im u=0\) and \(\rho_{\mathcal O}\ge x|u|^2\). The diagonalization of the leading \(2\times2\) block proves both formulas, with the kernel condition in the singular elastic case. The bound is a necessary condition, not by itself a guarantee of a physical microscopic spectral density.

Use the once-subtracted Omn\`es factor \(\Omega\) with phase \(\delta\) on the whole cut, normalized at reference \(s_*=0\). After elastic Watson phase removal \(H=F_1/\Omega\) is analytic in the plane slit from the second threshold \(s_2\) and real under conjugation. Take the shifted disk
\[
 z=\frac{\sqrt{s_2}-\sqrt{s_2-s}}{\sqrt{s_2}+\sqrt{s_2-s}},
 \qquad s(e^{i\theta})=s_2\sec^2(\theta/2),\quad 0<\theta<\pi.
\]
We fix the real Hardy class \(H=1+\sum_{n\ge1} a_n z^n\), \(a\in\ell^2_{\mathbb R}\) (normalization \(F_1(0)=1\)). The elastic interval corresponds to \(r\in[r_0,1)\), \(r_0>0\). A finite positive elastic measure \(\mu\) is assumed to give bounded embedding of \(H^2\) in \(L^2(\mu)\), as holds for bounded radial density by the Hilbert matrix bound. Write \(M_{nk}=\int r^{n+k}d\mu\) and \(b_n=\int r^n d\mu\), \(n,k\ge1\); \(M\) is bounded positive and \(b\in\ell^2\).

First consider normalized inelastic boundary measure \(d\theta/\pi\) and \(\eta_\epsilon=1-\epsilon h\), \(0<h\le1\) a.e., allowing vanishing at endpoints. This is an analytic scalar relaxation in which the phase-removed measure is normalized independently; it need not be generated by a physical \(S\)-matrix family. Its complete objective from \eqref{eq:gram} is
\[
 I_\epsilon(H)=\int |H(r)|^2d\mu+
 \int_0^\pi\left[\frac{2(\re H)^2}{2-\epsilon h}
                  +\frac{2(\im H)^2}{\epsilon h}\right]\frac{d\theta}{\pi}.
\]
At \(\epsilon=0\), \(\im H=0\) a.e. on the semicircle; the sine coefficients vanish, so \(H=1\) uniquely. Let \(U a=\sqrt2\sum a_n\sin(n\theta)\) be unitary onto real \(L^2(d\theta/\pi)\), \(V a=\sum a_n\cos(n\theta)\), and
\[
 D=U^* M_{1/h}U,\quad \alpha_\epsilon=\frac2{2-\epsilon h},\quad
 R_\epsilon=V^*M_{\alpha_\epsilon} V,\quad
 c_{\epsilon,n}=\int \alpha_\epsilon\cos(n\theta)\frac{d\theta}{\pi}.
\]
\(D\) is interpreted as a densely defined closed form; \(D^{-1}=U^* M_h U\) is bounded. Here \(M_g\) denotes multiplication by \(g\). The matrices \(R_\epsilon\) are uniformly bounded, and \(c_\epsilon=O(\epsilon)\) in \(\ell^2\) by Parseval.

\begin{lemma}\label{lem:deriv}
The exact normalized scalar minimum is
\[
 \inf I_\epsilon=\mu([r_0,1))+\int\alpha_\epsilon\frac{d\theta}{\pi}
 -\langle b+c_\epsilon,L_\epsilon^{-1}(b+c_\epsilon)\rangle ,
 \qquad L_\epsilon=\epsilon^{-1}D+M+R_\epsilon.
\]
In particular
\begin{equation}\label{eq:first}
 \inf I_\epsilon=1+\mu([r_0,1))+
 \epsilon\left[\frac12\int h\frac{d\theta}{\pi}
                      -\int h|Ub|^2\frac{d\theta}{\pi}\right]+O(\epsilon^2).
\end{equation}
\end{lemma}
\begin{proof}
Expanding the quadratic gives the displayed constant, a linear term \(2\langle b+c_\epsilon,a\rangle\), and the closed coercive form \(L_\epsilon\). Completing the square in its form norm proves the exact minimum. Its inverse is
\[
 L_\epsilon^{-1}=\epsilon D^{-1/2}
 [I+\epsilon D^{-1/2}(M+R_\epsilon)D^{-1/2}]^{-1}D^{-1/2}.
\]
This factorization remains valid for unbounded \(D\), and equals \(\epsilon D^{-1}+O(\epsilon^2)\) in operator norm. Expand \(\alpha_\epsilon=1+\epsilon h/2+O(\epsilon^2)\) uniformly to obtain \eqref{eq:first}.
\end{proof}

For example with \(h=\sin^2\theta\) and \(\mu=m\delta_r\), \(0<r<1\), \(b_n=mr^n\); multiplication by \(\sin^2\theta\) in the normalized sine basis is diagonal \(1/2\), with \(-1/4\) on the two off-diagonals of displacement two and an additional \(1/4\) at the first diagonal. Thus \(\langle b,D^{-1}b\rangle=3m^2r^2/4\); the derivative is \((1-3m^2r^2)/4\). Both signs persist for sufficiently narrow smooth densities and small positive continuous background. The positive term in \eqref{eq:first}, lost if the inelastic real cost is discarded, is essential. This observation motivates a test in which phase and modulus arise from one analytic unitary family.

\section{A relativistic two-channel analytic partial wave}
In dimensionless units take thresholds \(s_1=1,\ s_2=1+\Delta\), ultimately \(\Delta=10^{-4}\). Define \(\rho_j(t)=\sqrt{1-s_j/t}\) for \(t>s_j\), zero below for the open-channel phase space, and
\begin{equation}\label{eq:loop}
 J_j(s)=\frac{s}{\pi}\int_{s_j}^\infty
                      \frac{\rho_j(t)}{t(t-s)}dt .
\end{equation}
This standard subtracted right-cut loop is analytic off its cut, real analytic and \(J_j(0)=0\). Its imaginary part is positive in the upper half-plane and its upper rim has imaginary part \(\rho_j\). Substituting \(t=s_j/(1-u^2)\) changes \eqref{eq:loop} into \((2/\pi)\int_0^1 s u^2/(s_j-s+s u^2)\,du\). In particular above threshold
\[
 J_j^+(s)=(2+\rho_j\log[(1-\rho_j)/(1+\rho_j)])/\pi+i\rho_j,
\]
and for \(0<s<s_j\), \(J_j(s)=2[1-\sigma_j\arctan(1/\sigma_j)]/\pi\), \(\sigma_j=\sqrt{s_j/s-1}\). Thus \(\re J_j\le2/\pi\) on the real line, with square-root threshold behavior, and \(\re J_j=-\log s/\pi+O(1)\) at infinity.

Set
\[
 M_\epsilon=\begin{pmatrix}a&\sqrt\epsilon b\\ \sqrt\epsilon b&c\end{pmatrix},
 \quad t_\epsilon=[M_\epsilon-\operatorname{diag}(J_1,J_2)]^{-1},
 \quad a=c=2,\quad b=1.
\]
For small nonnegative \(\epsilon\), this has no first-sheet poles: the imaginary part of the inverse matrix is strictly negative in the upper half-plane, reflection gives the lower half-plane, and below threshold both diagonals exceed one, so the matrix is positive definite. On the physical cut a null vector must have zero open-channel components, and if the other channel is closed, nonzero mixing forces its component to vanish too. At zero mixing the closed diagonal is strictly positive; at the first threshold the same positive definiteness applies. The resolvent identity \(t^+-t^-=2i t^+\rho t^-\), \(\rho=\operatorname{diag}(\rho_1,\rho_2)\), proves exact unitarity of \(S=I+2i\sqrt\rho\,t^+\sqrt\rho\) on the open-channel space.

For any real constant source \(P_{\rm src}\), \(F=t_\epsilon P_{\rm src}\) is an analytic two-component production vector satisfying \(F^+-F^-=2it^+\rho F^-\). Its two-channel positive density is \(\rho_{\mathcal O}=\rho_1|F_1|^2+\rho_2|F_2|^2\). Above both thresholds the relation \(v^+=S v^-\) with \(v=\sqrt\rho F\) realizes the three-state Gram in dimension two; at \(\eta<1\) its Schur complement is saturated. Below \(s_2\) only channel 1 contributes. This does not mean an arbitrary scalar extremizer has an analytic second component. We use the scalar lower relaxation for all admissible analytic coupled production vectors and explicit genuine vectors for upper comparisons. The right-cut model is not required to satisfy crossing or left-cut constraints of a microscopic theory.

\section{Phase and modulus at weak coupling}
Put \(x=\rho_1\), \(y=\rho_2\) (zero below the second threshold), \(A=a-\re J_1\ge1\), \(C=c-\re J_2\ge1\), \(r=b^2C/(C^2+y^2)\), \(\tau=b^2 y/(C^2+y^2)\). Then
\[
 S_{11}=\frac{A-\epsilon r+i(x-\epsilon\tau)}
              {A-\epsilon r-i(x+\epsilon\tau)}.
\]
With the continuous phase \(\delta_\epsilon=\arg S_{11}/2\), \(\delta_0=\arctan(x/A)\), the derivatives are
\begin{equation}\label{eq:phase}
 d(s)=\partial_\epsilon\delta_\epsilon|_0=\frac{rx}{A^2+x^2},
 \quad
 1-\eta_\epsilon=\epsilon h(s)(1+O(\epsilon)),\qquad
 h(s)=\frac{2x\tau}{A^2+x^2}.
\end{equation}
Indeed the derivative of the average of the two arctangents gives \(d\), while \(\eta^2=1-4\epsilon x\tau/[(A-\epsilon r)^2+(x+\epsilon\tau)^2]\) gives a uniform relative remainder even where \(h\to0\). Below \(s_2\), \(\tau=0\) and \(\eta=1\).

The phase factor \(\Omega_\epsilon\) is changed with the coupling. At zero coupling \(\Omega_0(s)=a/(a-J_1(s))\) by its zero-free logarithm, boundary phase, normalization, and subtracted Cauchy formula (the logarithm grows at most as \(\log\log|s|\)). Define
\[
 \omega(s)=\partial_\epsilon\log|\Omega_\epsilon^+(s)/\Omega_0^+(s)|^2|_0
 =\frac2\pi\,\mathrm{PV}\int_{s_1}^\infty d(t)
                       \left(\frac1{t-s}-\frac1t\right)dt.
\]
The expansion \(|\Omega_\epsilon/\Omega_0|^2=1+\epsilon\omega+O(\epsilon^2)\) is uniform on the real rims. In detail, the explicit threshold formulas give phase Taylor remainder \(O(\epsilon^2)\) in any fixed Hölder exponent below \(1/2\) on bounded intervals, vanishing at \(s_1\). At infinity \(d=O(\log^{-3}s)\), \(d'=O((s\log^4s)^{-1})\), with analogous \(O(\epsilon^2)\) estimates for the remainder after differentiating the arctangent expressions. The principal value on compact intervals is bounded by local subtraction, extending by zero at the vanishing lower endpoint. At large \(s\) split into \(t<s/2\), \(s/2<t<2s\), and \(t>2s\). The central interval uses the derivative bound after subtracting the local value; the far tail uses integrability of \(\log^{-3}(t)/t\). These also bound the subtracted integral. The analytic log ratio tends to a finite limit at infinity, so its real-part bound extends throughout the slit sheet. In particular the ratio and its inverse are bounded. Holding \(\Omega\) fixed would instead give an incorrect derivative at fixed physical weight.

\section{Fixed weights and both signs of the constrained infimum}
Choose a positive measure \(\nu\) of mass one and bounded positive radial density on \([r(s_1),1)\), for example density proportional to \(1-r\). Let \(m>0\) and set the positive weight \(w_m(s)\), \emph{fixed as \(\epsilon\) varies}, by
\begin{align*}
 w_m(s)\rho_1(s)|\Omega_0(s)|^2ds
 &=d\theta/\pi,\quad s>s_2,\\
 &=m\,d\nu(r),\quad s_1<s<s_2.
\end{align*}
The weight can have an integrable inelastic threshold singularity; it is not claimed to be a conventional QCD moment. We consider analytic real production vectors obeying coupled Watson unitarity and \(F_1(0)=1\), with \(F_1/\Omega_\epsilon\) in the real Hardy class on the shifted disk. Denote the infimum of \(\int w_m\rho_{\mathcal O}\,ds\) over this class by \(I_{\rm phys}(\epsilon,m)\). In this notation the word physical means the specified analytic two-channel partial-wave class, not crossing-complete QFT. At \(\epsilon=0\), the scalar Hardy phase constraint implies \(H=1\), and the analytic constant-source vector \(P_{\rm src}=(a,0)\) attains \(F=(\Omega_0,0)\). Thus \(I_{\rm phys}(0,m)=1+m\).

\begin{theorem}\label{thm:both}
For the family above with \(\Delta=10^{-4}\), for every sufficiently small fixed \(m>0\), \(I_{\rm phys}(\epsilon,m)-(1+m)\) is positive and of order \(\epsilon\). For every sufficiently large fixed \(m\), the difference is negative with magnitude of order \(\epsilon\), as \(\epsilon\downarrow0\). Both directions use the same analytic unitary scattering family and weights fixed during the coupling variation. No equality of sharp first derivatives for the full analytic production-vector problem is asserted.
\end{theorem}
\begin{proof}[Lower bound and strengthening]
At fixed \(w_m\), the real boundary coefficient in the relaxed scalar Gram cost is \(1+\epsilon(\omega+h/2)+O(\epsilon^2)\), the imaginary coefficient \(2(1+O(\epsilon))/(\epsilon h)\), and the elastic measure \(m(1+\epsilon\omega+O(\epsilon^2))\nu\). Use the notation of Lemma~\ref{lem:deriv}, now with \(D=U^*M_{1/h}U\), \(h>0\) a.e. and bounded. The quadratic form satisfies \(\epsilon D^{-1/2}L_\epsilon D^{-1/2}=I+O(\epsilon)\) in bounded operator norm: the multiplicative imaginary error is uniform, and the elastic and real terms bounded. The linear term is \(m b_\nu+O(\epsilon)\), \(b_{\nu,n}=\int r^n d\nu\). Completing the square as before gives the exact relaxed scalar optimum
\begin{equation}\label{eq:realder}
 I_{\rm rel}=1+m+\epsilon(B_\Delta+m A_\nu-m^2 Q_\nu)+O(\epsilon^2),
\end{equation}
where
\[
 B_\Delta=\int(\omega+h/2)\frac{d\theta}{\pi},\quad
 A_\nu=\int\omega\,d\nu,\quad Q_\nu=\int h|U b_\nu|^2\frac{d\theta}{\pi}>0 .
\]
The strict last inequality follows from \(r>0\), unitarity of \(U\) and \(h>0\) a.e. The constants are finite. In \eqref{eq:realder} the term \(\omega\) is the actual co-variation of the Omn\`es factor at fixed \(w_m\), both on the elastic segment and the rim.

Split the Cauchy source for \(\omega\) at \(s_2\). The inelastic-source part is the real boundary value of an analytic logarithm on the shifted disk, normalized to zero at the center. Its boundary average vanishes: the radial harmonic means vanish and converge in \(L^1\), since the threshold constant term gives only an integrable logarithm (subtract \(d(s_2)\) locally), and the Hölder remainder and large-\(s\) behavior give the regular bounded remainder. Real symmetry identifies the full-circle average with the half-circle average. The elastic-source part above threshold is negative, but \(d(t)\le\sqrt\Delta\) for \(s_1<t<s_2\). Since \(s(\theta)-t\ge s_2-t+s_2\theta^2/4\),
\[
 \left|\int \omega_{\rm elastic\ source}(s(\theta))\frac{d\theta}{\pi}\right|
 \le\frac{2\sqrt\Delta}{\pi}\int_{1}^{s_2}[(s_2-t)^{-1/2}+1]dt
 =\frac2\pi\sqrt\Delta(2\sqrt\Delta+\Delta).
\]
On \(\theta\in[\pi/3,\pi/2]\), \(s\in[4s_2/3,2s_2]\), both \(x,y\in[1/2,1]\) and \(\re J_j\ge0\) by the explicit loop with \(\rho_j<0.71\), so \(A,C\le2\). Hence \(h\ge1/50\) and \(\int h/2\,d\theta/\pi\ge1/600\). With \(\pi>3\) and the chosen \(\Delta\), \(B_\Delta>0.00153\). Thus for sufficiently small positive fixed \(m\) the derivative in \eqref{eq:realder} is positive. The scalar cost is a necessary bound on every admissible production vector, so it proves a strict linear increase relative to the attainable baseline. A feasible comparison below has cost \(1+m+O(\epsilon)\), completing the order statement.
\end{proof}
\begin{proof}[Analytic two-channel comparison and weakening]
Choose the real constant source
\[
 P_{\rm src}(\epsilon)=
 (a+\epsilon(bp-b^2)/c,\ \sqrt\epsilon p)^T,\qquad p=10,
\]
and \(F=t_\epsilon P_{\rm src}\). Direct inversion at zero gives \(F_1(0)=1\). On the cut,
\begin{align*}
 F_1/\Omega_0&=1+\epsilon R_p+O(\epsilon^2),\\
 R_p&=\frac{bp}{a}\left(\frac1c-\frac1{c-J_2}\right)
      +b^2\left(\frac1{(a-J_1)(c-J_2)}-\frac1{ac}\right),\\
 F_2/\Omega_0&=\sqrt\epsilon
       \frac{-ba+(a-J_1)p}{a(c-J_2)}+O(\epsilon^{3/2}).
\end{align*}
The expansions are uniform on the physical rims because both inverse denominators are bounded and \((a-J_1)/(c-J_2)\) is bounded, tending to one at infinity. On the sheet, \(F_1/\Omega_0\) is bounded by the explicit inverse, pole exclusion and its boundary and asymptotic bounds; \(\Omega_0/\Omega_\epsilon\) is bounded as above. The elastic Watson phase cancels the discontinuity on \([s_1,s_2]\) in \(F_1/\Omega_\epsilon\); boundedness removes endpoint singularities, so the ratio belongs to the required real Hardy class. The constructed \(F_2\) is analytic, not an arbitrary boundary completion.

On the elastic segment \(J_2>0.6\) from the below-threshold formula with \(\sigma\le0.01\); hence \(c-J_2<1.4\). Also \(c-J_2,|a-J_1|\ge1\). Therefore
\[
 \re R_{10}\le 5(1/2-1/1.4)+(1-1/4)=-9/28.
\]
The actual elastic cost of this vector is \(m[1+2\epsilon\int\re R_{10}d\nu+O(\epsilon^2)]\). The inelastic cost is
\(\int[|F_1/\Omega_0|^2+(y/x)|F_2/\Omega_0|^2]d\theta/\pi=1+O(\epsilon)\), since \(y/x\le1\). Its finite coefficient is independent of \(m\). For sufficiently large fixed \(m\), the physical feasible cost is thus strictly smaller than \(1+m\) by order \(\epsilon\); the scalar relaxation \eqref{eq:realder} bounds the infimum below by \(1+m-O(\epsilon)\). For any fixed \(m\) this vector has cost \(1+m+O(\epsilon)\), as needed for the preceding strengthening statement.
\end{proof}

\section{When the scalar optimum is the genuine coupled-channel infimum}
\label{sec:density}
The comparison above proves both signs without identifying the actual optimal
coefficient. We now ask whether an apparently relaxed scalar Hardy extremum is
in fact asymptotically or exactly attainable in spectral cost by analytic
production vectors with an analytic second channel. The answer depends on
an important global growth premise. Retain exactly the right-cut family,
normalization, fixed weights $w_m$, and scalar Hardy class of the earlier
sections. In the class used in Theorem~\ref{thm:both} we did not impose a
polynomial bound on the two components away from the physical cut. We prove
exact equality of infima in that class for each sufficiently small positive
coupling. We then impose the additional explicit restriction that the
\emph{entire source vector} is polynomially bounded on the full complex plane.
This restriction gives a strictly higher directional minimum for the same
scattering and weights. Polynomial source factors combined with asymptotic
conditions are standard in coupled-channel Omn\`es methods \cite[Eq.~(15)]{mo}; it is
not an innocuous omission to replace them by arbitrary entire sources.

\subsection{A weighted analytic completion theorem}
Write $D_1=a-J_1$, $D_2=c-J_2$, $D_\epsilon=D_1D_2-\epsilon b^2$, and
\[
      Z_\epsilon=D_\epsilon\Omega_\epsilon .
\]
The function $Z_\epsilon$ extends across the elastic interval to the shifted
slit plane because $D_\epsilon$ is the inverse denominator with opposite
Watson phase there. It is analytic and zero free; the endpoint at $s_1$ is
removable by the bounded threshold formulas. At $\epsilon=0$ it equals
$aD_2$. In the shifted disk $Z_\epsilon^{-1}$ is bounded and
$Z_\epsilon=O(1+|\log(1+|s|)|)$ near infinity, by the explicit loop,
pole exclusion and the bounded Omn\`es ratio established previously
(equivalently $Z_\epsilon=aD_2(1-\epsilon b^2/(D_1D_2))\Omega_\epsilon/\Omega_0$).
Thus $Z_\epsilon$ itself belongs to $H^2$; the logarithmic upper bound is
square integrable on disk radii uniformly (the only infinity is at $z=-1$).

We need somewhat finer rim estimates. For $s>s_2$ set
$L_s=1+\log(1+s)$ and recall $x=\rho_1>0$, $y=\rho_2>0$.
All constants below may depend on the fixed threshold gap $\Delta>0$.
The loop formulas give $A,C\asymp L_s$, and $x$ is bounded
below by a fixed positive number. From \eqref{eq:phase},
\begin{equation}\label{eq:rimcomp}
 h(s)\asymp y/L_s^4,\qquad |Z_\epsilon|\asymp L_s,
             \qquad |\im Z_\epsilon|\le C_1 y.
\end{equation}
To see the last, factor $D_\epsilon=D_2[U-i(x+\epsilon\tau)]$,
$U=A-\epsilon r\asymp L_s$. The factor
$[U-i(x+\epsilon\tau)]\Omega_\epsilon^+$ has uniformly bounded modulus;
its argument is half the difference of
$\arctan((x-\epsilon\tau)/U)$ and $\arctan((x+\epsilon\tau)/U)$, hence its
imaginary part is $O(\epsilon\tau/U)=O(\epsilon y/L_s^3)$.
Here $\tau=b^2y/(C^2+y^2)$. Multiplying by $D_2=C-iy$ proves the required
bound including the vanishing at the second threshold. In particular all
estimates are uniform as $y\downarrow0$; no spurious finite imaginary part
is introduced by passing to the shifted disk.

For real analytic disk functions $k$ with $k(0)=0$ introduce the norm
\[
 \|k\|_{\mathcal X}^2=\|k\|_{H^2}^2+
        \int_0^\pi |\im k(e^{i\theta})|^2/h(s(\theta))\,d\theta/\pi.
\]
For each fixed $\epsilon>0$ small, this norm controls convergence of the
complete relaxed objective: its real-rim and elastic terms are bounded
quadratic forms on normalized Hardy functions (bounded elastic radial
embedding and bounded Omn\`es ratio); the imaginary-rim coefficient is
comparable to $1/(\epsilon h)$. We use the norm for differences at fixed
normalization, not as a growth premise on $F_2$ away from the cut.

\begin{theorem}[Completion by entire sources in spectral-cost closure]\label{thm:density}
For sufficiently small fixed $\epsilon>0$ and every fixed $m>0$, the
infimum $I_{\rm phys}(\epsilon,m)$ in Theorem~\ref{thm:both} equals the
complete scalar relaxed minimum $I_{\rm rel}(\epsilon,m)$, even when the
production vectors are required to be $F=t_\epsilon P$ with $P$ a real entire
vector. More precisely every normalized real scalar Hardy function of finite
relaxed cost can be approximated in the norm of $\mathcal X$ (on differences)
by $F_1/\Omega_\epsilon$ for such genuine two-channel production vectors.
The infimum is sharp; attainment by one entire source vector is not asserted.
In particular its actual first variation is exactly
\[
 B_\Delta+m A_\nu-m^2 Q_\nu
\]
with the coefficients of \eqref{eq:realder}. It has precisely one positive
zero
\[m_c=\frac{A_\nu+\sqrt{A_\nu^2+4B_\Delta Q_\nu}}{2Q_\nu},\]
and opposite signs on its two sides for the chosen $\Delta=10^{-4}$. At the zero, no
second-order sign is asserted.
\end{theorem}
\begin{proof}
Use the feasible constant-source baseline $P^b=(a-\epsilon b^2/c,0)^T$,
which has $F_1^b(0)=1$. Write $H_b=F_1^b/\Omega_\epsilon$; it is bounded,
analytic on the shifted disk, and of finite relaxed cost by exact Gram
saturation. For any desired $H$, put $k=H-H_b$. The imaginary half-rim value
of a real-coefficient Hardy $k$ with $k(0)=0$ determines all coefficients
by the sine transform $U$ of Section 2, with norm equivalent to its
unweighted $L^2$ norm. Approximate this imaginary value in $L^2(d\theta/h)$
by real smooth functions compactly supported in $(0,\pi)$, and reconstruct
zero-normalized real Hardy functions by the sine coefficients. Smooth compact
support permits a smooth odd periodic extension, so the reconstructed
functions have smooth bounded real and imaginary boundary values. Because
$h$ is bounded, weighted convergence also implies $H^2$ convergence. It
suffices by a diagonal approximation to approximate each of these smooth
$k$'s in $\mathcal X$.

Fix one such smooth $k$ and let $G=Z_\epsilon k$, a zero-normalized real
Hardy function. Its imaginary boundary value $v=\im G$ is in
$L^2(W d\theta)$ with $W=L_s^2/y$: indeed
$v=(\re Z_\epsilon)\im k+(\im Z_\epsilon)\re k$, with the first summand
compactly supported away from the endpoints and the second bounded by
$C y\|\re k\|_\infty$. The latter has finite weighted norm since
$\int yL_s^2d\theta<\infty$ (near $\pi$, $L_s=O(1+|\log(\pi-\theta)|)$).
We shall approximate $v$ by imaginary parts $-y p(s)$ with
$p(s)=P(e^{-s})$ a real polynomial in $e^{-s}$.
Indeed $-v/y$ is in $L^2(yL_s^2d\theta)$; this finite measure pushes forward
under $s\mapsto e^{-s}$ to a finite Borel measure on the compact interval
$[0,e^{-s_2}]$. Continuous functions and then real polynomials are dense
in its $L^2$ space. This uses boundedness of $p$ on the positive rim,
not in the entire complex plane. There is no density claim for ordinary
polynomials in $s$ under a polynomial-growth requirement.

For each such $p$ define
\begin{equation}\label{eq:Gp}
 G_p(s)=-\frac{s}{\pi}\int_{s_2}^\infty\frac{y(t)p(t)}{t(t-s)}dt,
 \qquad R_p^{\rm ent}(s)=D_2(s)p(s)-G_p(s).
\end{equation}
The first is normalized to zero, real analytic, and has imaginary part
$-y(s)p(s)$ on the upper rim by the Cauchy formula. It belongs to real
$H^2$ on the shifted disk. Here are details of the last assertion: split
$p(s)=p_\infty+\widetilde p(s)$, with $\widetilde p$ exponentially decaying
with its derivatives on the positive line. The constant part is
$-p_\infty J_2(s)$, which has only logarithmic growth at infinity and a finite
threshold limit. The remaining subtracted transform is uniformly bounded:
oncompact tails converge due to exponential decay, on finite real intervals
use local Hölder subtraction for $y\widetilde p$ extended by zero below
threshold (at the endpoint it vanishes as the square root), and at infinity
split $t<|s|/2$, $|s|/2<t<2|s|$, $t>2|s|$; on the middle interval near
the rim use the exponentially small derivative after subtracting the value
at $\re s$. The same estimates bound complex points off the rim using the
Cauchy integral, or the maximum principle on increasing slit domains.
Thus the analytic function is bounded except for the constant-source
logarithm, which is in disk $H^2$.

The key is that the second expression in \eqref{eq:Gp} is real \emph{entire}:
\begin{equation}\label{eq:entire}
 R_p^{\rm ent}(s)=c p(s)-\frac{s}{\pi}\int_{s_2}^\infty
                 \frac{y(t)[p(s)-p(t)]}{t(t-s)}dt .
\end{equation}
The divided difference is entire in $s$ for fixed $t$ (including $s=t$);
on every compact set of $s$, large $t$ contributes at most a constant times
$t^{-2}$, since $p$ is bounded on the real positive axis. On a finite $t$
interval the divided difference is locally uniformly bounded by analyticity.
Normal convergence on compact sets proves entirety and real symmetry,
without an unverified gluing argument at the threshold.

Define the actual production vector by
\[
 P^{(p)}=P^b+(p,R_p^{\rm ent}/(\sqrt\epsilon b))^T,\qquad
 F^{(p)}=t_\epsilon P^{(p)}.
\]
Since both source components are entire and real on the real axis, this is
analytic in the original right-cut sheet, has no first-sheet poles and
satisfies coupled production unitarity. Its scalar component is exactly
$H^{(p)}=H_b+G_p/Z_\epsilon$, with $H^{(p)}(0)=1$. It belongs to real
$H^2$ because $Z_\epsilon^{-1}$ is bounded. The analytic division is
legitimate on the shifted disk and cancels the elastic cut as required.

If $-yp$ tends to $v$ in the weighted norm, $G_p-G$ tends to zero in $H^2$
because both have zero real normalization, and the Hardy norm is a fixed
multiple of the unweighted imaginary boundary norm; $W$ is bounded below.
The estimate of $\mathcal X$ convergence for the quotient is
\[
 \left\|\frac{\im[(G_p-G)/Z_\epsilon]}{\sqrt h}\right\|_2
 \le C_2\left(\|\sqrt W\,\im(G_p-G)\|_2+\|\re(G_p-G)\|_2\right).
\]
Indeed, write the imaginary part of division as
$[(\re Z_\epsilon)\im(G_p-G)-(\im Z_\epsilon)\re(G_p-G)]/|Z_\epsilon|^2$,
then apply \eqref{eq:rimcomp}. The first multiplier divided by $\sqrt h$
is bounded by $C L_s/\sqrt y$, the second by $C\sqrt y$. Together with the
bounded analytic inverse for the Hardy norm this proves convergence in
$\mathcal X$. In particular the approximants have finite complete Gram cost,
not just a finite scalar real-quadrature term. Their two-channel spectral
costs equal their scalar costs by exact two-channel Gram saturation on the
inelastic rim and elastic Watson equality on the elastic band.
The first part follows. The reverse inequality holds for all admissible
analytic production vectors by the Gram bound, so the equality of infima
is independent of the existence of an exact analytic second channel for the
unique scalar minimizer. Substituting the exact relaxed expansion
\eqref{eq:realder} proves the derivative and the unique positive zero
($B_\Delta,Q_\nu>0$).
\end{proof}

\subsection{Why a polynomially bounded source changes the answer}
The approximants above may grow exponentially or faster in some directions
away from the cut. That freedom may be inadmissible in dispersive models
with global asymptotic constraints. To resolve this issue rather than just
flag it, now impose that $P$ is an entire real vector bounded on the whole
complex plane by some polynomial in $1+|s|$ (degree may depend on the
vector). The Cauchy coefficient estimate then makes both components
polynomials. At large positive $s$, $D_j\sim\log s/\pi$ and both phase spaces
tend to one, so $\log(s)\,t_\epsilon$ and its inverse have uniformly bounded
norms and converge to fixed invertible scalar multiples of the identity.
The weight satisfies $w_m(s)\asymp (\log s)^2s^{-3/2}$ there, by its definition
at the disk rim and $\Omega_0\asymp1/\log s$. Thus for large positive $s$,
\[
 w_m(s)\rho_{\mathcal O}(s)\asymp s^{-3/2}\|P(s)\|^2 .
\]
If a component has degree at least one its contribution has divergent
integral. The only finite-cost polynomial sources are constants, not an
arbitrary increasing polynomial family whose spectral costs approximate the
unrestricted minimum. This conclusion is for our fixed weights, not for
arbitrary other dispersive moments.

\begin{theorem}[Strict first-variation gap under polynomial-source growth]\label{thm:poly}
For every fixed positive $m$, in the polynomially bounded entire-source
class let $I_{\rm poly}(\epsilon,m)$ denote the minimum with the same
normalization. Its first variation exists and is the minimum of the
explicit real quadratic shown below. It is \emph{strictly larger} than
$B_\Delta+m A_\nu-m^2Q_\nu$ for every $m>0$. In particular for all small
positive $\epsilon$ (with $m$ fixed) the stronger growth restriction produces
a strict cost gap of order $\epsilon$, even though it uses exactly the same
elastic and inelastic on-cut scattering data.
\end{theorem}
\begin{proof}
Parameterize the normalized constant source by a free real $p$ as
$P=(a+\epsilon(bp-b^2)/c,\sqrt\epsilon p)^T$; at any fixed $\epsilon>0$ this
includes every normalized constant source. The expansions in the previous
section give the following quadratic in $p$:
\begin{align*}
 \mathcal J_m(p)={}&2m\int\re R_p\,d\nu+
 2\int_0^\pi\re R_p\frac{d\theta}{\pi}\\
 &+\int_0^\pi\frac yx\left|\frac{-ba+D_1p}{aD_2}\right|^2
                                    \frac{d\theta}{\pi},
\end{align*}
where here $R_p$ is the first-variation function defined in the proof of
Theorem~\ref{thm:both}, not the entire function $R_p^{\rm ent}$ in
\eqref{eq:entire}. The quadratic coefficient of $\mathcal J_m$ is strictly
positive since $y/x>0$ a.e. and $D_1,D_2$ do not vanish. For every fixed $p$,
$\int w_m\rho_{\mathcal O}=1+m+\epsilon\mathcal J_m(p)+O(\epsilon^2)$,
with the positive quadratic term coming from the actual second channel.
Moreover the exact cost is itself quadratic in $p$ at every $\epsilon>0$.
Evaluating it at $p=0,1,-1$ proves convergence of all coefficients of the
affine-rescaled quadratic to those of $\mathcal J_m$. Its unique minimizing
$p_\epsilon$ converges to the minimizer of $\mathcal J_m$, so
\[
 I_{\rm poly}=1+m+\epsilon\min_{p\in\mathbb R}\mathcal J_m(p)+O(\epsilon^2).
\]
This argument does not interchange an unrestricted limiting minimization
with an uncontrolled expansion for growing $|p|$.

It remains to prove a strict gap, not merely $\ge$ from the scalar relaxation.
For the scalar first-order minimization the real coefficient displacement
$a/\epsilon$ in Lemma~\ref{lem:deriv} has unique minimizer
$-mD^{-1}b_\nu$. Equivalently its analytic phase-removed tangent $k_*$ has
imaginary rim value
\[
 \im k_*=-m h\int\frac{r\sin\theta}{1-2r\cos\theta+r^2}\,d\nu(r).
\]
This follows by summing the sine series of $b_\nu$ (pointwise at $\theta$ near
$\pi$ by the bounded geometric kernel, or first with an Abel factor).
It is $O(mh(\pi-\theta))$ near $\pi$ and hence
$O(m L_s^{-4}(\pi-\theta))$ in the high-energy limit. For the actual constant
source of parameter $p$, the phase-removed tangent is
$k_p=R_p-\partial_\epsilon(\Omega_\epsilon/\Omega_0)|_0$, whose imaginary
part by \eqref{eq:phase} and the explicit $R_p$ formula is exactly
\[
 \im k_p=\frac{b^2Ay}{(A^2+x^2)(C^2+y^2)}
                -\frac{bp y}{a(C^2+y^2)} .
\]
These are functions on the true inelastic rim; the common phase variation
was removed, not set to zero. At infinity $A,C\sim\log s/\pi$ and $y\to1$.
If $p\ne0$ the second term has nonzero order $(\log s)^{-2}$ and dominates;
if $p=0$ the first term is strictly positive of order $(\log s)^{-3}$.
Neither can equal $\im k_*$ a.e. near the endpoint. The tangent cost
$\mathcal J_m(p)$ is exactly the scalar first-order quadratic evaluated at
$k_p$, since Gram saturation is exact and the explicit coefficient expansion
is integrable. One can justify taking this tangent cost by direct expansion
of the two-channel density: $F_1/\Omega_0$ is bounded uniformly on the rims,
so is the first-order remainder, and the second-channel rescaling is bounded
by the explicit denominators (the high-energy ratios of $D_j$ are bounded).
Consequently dominated convergence gives precisely the scalar quadratic's
value at fixed $p$; its imaginary weighted integrability follows either
from the displayed formula and \eqref{eq:rimcomp} or from the direct density.
The scalar tangent quadratic is strictly convex in the $D$ form norm, with
its unique minimizer as above, so $\mathcal J_m(p)$ is strictly greater
than its minimum for every finite $p$. Since the real quadratic
$\mathcal J_m$ attains its own minimum, the strict inequality persists at
that minimizer. This proves the asserted actual growth-restricted cost gap.
\end{proof}
The lesson is not that analytic completion always works for form factors
of a local QFT. In this right-cut model its cost closure can be saturated
by entire sources with uncontrolled complex-plane asymptotics, and the
same saturation is provably false if one enforces even the specified entire
polynomial growth condition. It is precisely the additional global growth
premise, not an on-cut elastic/inelastic modulus manipulation, that is decisive
here. Physical crossing, left cuts, microscopic locality and alternative
weights may introduce different constraints.

\section{Limits of the comparison}
The example holds fixed the scattering model across the two tests while choosing two different fixed positive spectral weights. The sign arises from competing real inelastic cost, phase variation, and freedom to redistribute analytic production amplitude toward a second channel. The scalar Hardy inverse is an established variational mechanism; the new comparison is that its full-cost directional criterion admits both signs and these signs persist in an analytic unitary family with a genuine two-channel vector. The scalar minimum is exactly the analytic infimum in cost closure in the unrestricted entire-source class, not necessarily attained by one source. The strict polynomial-source gap demonstrates why this conclusion cannot be transferred to arbitrary dispersive growth restrictions. We have not proved any universal sign for a prescribed QCD sum rule or a crossing-complete local QFT example. The example cannot be used to replace a bound in a model with different analytic/growth assumptions. No experimental fit or submission is claimed.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Data and code availability}
No experimental data are used. The accompanying reproducibility archive contains the supplied algebraic check scripts and verification records; the analytic argument is given in the text.

\end{document}